\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\Nm}{\operatorname{N}}
\newcommand{\disc}{\operatorname{disc}}\newcommand{\OO}{{\mathcal O_*}}
\newcommand{\N}{\operatorname{N}}

\title[Cubic norm planes and splitting fields]{Cubic norm planes, coincident splitting fields and sextic factors}
\author{Vedran Men\dj u\v{s}i\'c}
\author{Santiago Pineda Montoya}
\date{1 January 2027}
\thanks{Research manuscript.}
\begin{document}
\begin{abstract}
For each positive integer \(n\) we solve the Hoshi--Miyake
equation \(H_n(x,y)=1\) and, more generally, classify all
representations of divisors of \(n\). We extend the classification
to integers supported on the prime divisors of \(n\) under explicit
local conditions. For the cubic \(T^3+nT+n\) we also determine all
coincidences of splitting fields among integral parameters of
negative discriminant. There are fourteen unordered pairs.
The two classifications use different properties of cubic units.
The first imposes a linear condition on a unit, while the second
requires two powers of a common unit to have trace three.
A related trace calculation excludes the six sextics left by
Tzermias. We give an independent matrix proof of this exclusion
and prove that every irreducible factor of the reduced signed
Cauchy--Liouville--Mirimanoff polynomial has degree at least
twelve for every index \(m\ge14\).
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and main results}
For which distinct integers \(m,n\) do the cubics
\(T^3+mT+m\) and \(T^3+nT+n\) have the same splitting field?
Hoshi and Miyake \cite[Theorem 2 and Table 2]{HM} related this
question to representations by the binary cubic form
\[
 H_n(x,y)=x^3-2nx^2y-9nxy^2-n(2n+27)y^3.
\]
The equation \(H_n(x,y)=1\) always has the solution \((1,0)\).
Two further solutions in their table are
\(H_1(5,1)=1\) and \(H_2(-15,-2)=1\).
Are there others as \(n\) runs through the positive integers?
We answer this question by allowing the right-hand side to be
any divisor of \(n\).

The field problem requires a second argument. The divisibility
condition in the field criterion of \cite{HM} permits values of
\(H_n\) beyond the divisors of \(n\). We instead compare units in
a common cubic field. This yields a complete list in the range of
negative discriminant. Corollary~5 of \cite{HM} treats the range
\(-10\le n\le5\), \(n\ne0\), and Tinkov\'a, Visser and Yatsyna
\cite[Proposition 6.5]{TVY} study a computational subfamily with
cubic parameters.
\begin{introtheorem}[Divisors]\label{a}
For every $n\ge1$, the integral solutions for which $H_n(x,y)$ is a positive divisor of $n$ consist of
\[
 (c,0)\quad(c\in\Z_{>0},\ c^3\mid n)
\]
and exactly the following additional rows.
\[
\begin{array}{c|r r|c}
 n&x&y&H_n(x,y)\\ \hline
 1&5&1&1\\
 2&-15&-2&1\\
 4&12&1&4
\end{array}
\]
Negative divisors are obtained by negating both coordinates.
\end{introtheorem}

Theorem~\ref{th:thue} gives a second proof for the right-hand
side one. It works in the order \(\Z[t]\) generated by a root of
\(T^3+nT+n\) and reduces all integer exponents to eight finite
certificates. For general bounds on representations of unity
see Bennett \cite{Ben} and the survey in \cite{Oka}. The
simplest-cubic family in \cite{Hos} has positive square discriminant.

The next question is which exponents of the primes dividing \(n\)
we can allow on the right-hand side. Only primes whose exponent
in \(n\) is a multiple of three require a further hypothesis.
\begin{introtheorem}[Supported values]\label{b}
Let $n,d\ge1$ be integers and suppose every prime dividing $d$ divides $n$.
For $q\mid n$ put $e=v_q(n)$ and $f=v_q(d)$. At each $q$ with $3\mid e$ assume at least one of the following holds.
\begin{enumerate}
\item $f\le e$, or $q=3$ and $f\le e+3$.
\item $W^3+n/q^e$ is irreducible over $\mathbb F_q$.
\end{enumerate}
There is no condition on $f$ at other primes of $n$. All integral solutions of $H_n(x,y)=d$ are given by the applicable rows of the following table, where $c$ runs through positive integers.
\[
\begin{array}{c|c|c}
 \text{parameter}&d&(x,y)\\ \hline
 \text{any } n&c^3&(c,0)\\
 1&1&(5,1)\\
 2&c^3&(-15c,-2c)\\
 4&4c^3&(12c,c)
\end{array}
\]
\end{introtheorem}
Every integer $n>1$ for which $3\nmid v_q(n)$ at every $q\mid n$ admits the entire classification for arbitrary $d$ supported on $n$. This includes every cube-free parameter and also parameters such as $16$. No relation is imposed between exponents at different primes. Proposition~\ref{exact} and Corollary~\ref{strongb} characterize the
local step by a valuation test and extend the range at three.
Section~\ref{limits} gives examples where unrestricted support fails.
The proofs of Theorems~\ref{a} and \ref{b} are in Section~\ref{descent}.

\begin{introtheorem}[Coincident fields]\label{fields}
Let $K_n$ be the splitting field of $T^3+nT+n$ over $\Q$. On the set of nonzero integers $n\ge-6$, the complete list of nonsingleton classes for equality of $K_n$ is
\[
\begin{gathered}
 \{-6,12,54,48000\},\quad\{-5,625\},\quad\{-4,128\},\\
 \{-3,27\},\quad\{-2,3456\},\quad\{1,300763\},\\
 \{2,208974222\},\quad\{4,3456000\},\quad\{30,1270423980\}.
\end{gathered}
\]
No parameter in this range has a partner outside it. The same classes describe isomorphism of the cubic fields.
\end{introtheorem}
The class of size four contributes six unordered pairs and the
eight classes of size two contribute one each. Many of the individual
coincidences appear in \cite[Table 2]{HM}. Section~\ref{nf:field}
proves that the list is exhaustive in this range. The case of two
totally real cubics remains outside the classification.

\subsection{From the cubic to sextic factors}
The same cubic enters a factorization problem through the identity
\[
 X^3\bigl((X+1+X^{-1})^3+n(X+1+X^{-1})+n\bigr)
   =(X^2+X+1)^3+nX^2(X+1)^2.
\]
It turns the question of whether a particular sextic divides a
signed power sum into a question about the vanishing of a cubic
trace. We use the following normalization.
Put $A=X^2+X+1$, $B=X(X+1)$, $F_m=X^m+1+(-1-X)^m$,
$e_m=(-m\bmod 3)\in\{0,1,2\}$, $\delta_m=m\bmod2$ and
$E_m=F_m/(A^{e_m}B^{\delta_m})$. Overall signs and nonzero rational scalars are immaterial.
\begin{introtheorem}[Sextic exclusion]\label{th:clm}
For every integer $m\ge14$ and every irreducible factor $P$ of
$E_m$ over $\Q$, we have
\[
 \deg P\ge12 .
\]
In particular this holds for every prime $p\ge17$.
\end{introtheorem}
Tzermias \cite[Theorem 1.1]{T1} handled the prime class $p\equiv2\bmod3$. For $p\equiv1\bmod3$, \cite[pp.~23--24]{T2} reduced the question to six exceptional candidates. We give an independent certificate for each candidate in Proposition~\ref{prop:six}. The general argument uses the rational trace classification in Theorem~\ref{rec:trace}. The symmetry argument in Proposition~\ref{allindex} completes the proof.
At $m=13$ the reduced polynomial is $-13(A^3+2B^2)$, while at $m=14$
it has degree twelve. These examples show that both the uniform
threshold and the degree bound are sharp.

\subsection{Earlier work and the two routes to the degree bound}
Helou \cite{Hel} studied the prime-index symmetries.
Karapetyan and Hambardzumyan \cite[Theorems 1.5 and 1.7]{KH}
give the root geometry and symmetry for even indices, square-free
indices and squares of primes. Our argument for arbitrary odd indices
uses two transformed roots with the same positive local valuation.
For related sign conventions and the invariant formulation see
\cite{Nan} and \cite[Theorem 4.9]{NanTh}. Irick \cite[Theorem 2.3.13]{Iri}
records the six possible exceptions, and Lynch \cite{Lyn} discusses
several composite families.

The coprimality theorem of Beukers \cite{Beu} and the effective
recurrence estimates of Mignotte, Shorey and Tijdeman \cite{MST}
enter the earlier reduction in \cite{T2}. Beukers
\cite[Theorem 1]{B91} gives a bound on the number of zeros of
a nondegenerate rational ternary recurrence. Here we need their
positions. The argument in Section~\ref{sextic} only uses six
small companion matrices after the reduction of \cite{T2}.
The all-index proof in Section~\ref{fullsym} is independent of that
reduction. Robinson's abstract \cite{Rob} discusses sextics, and
\cite[Remark 1.3]{T2} describes bounds of Samak\'e \cite{Samake}.
Their full treatments were unavailable for a priority comparison.
\section{Proof strategy and dependencies}
The distinction between the two unit arguments is useful. In
Section~\ref{unity}, the coefficients of a single unit must satisfy
a linear relation. Writing the unit as a power turns that relation
into a recurrence, and a nonzero first lift isolates each zero in
its residue class. In Sections~\ref{large} and~\ref{descent}, a
local argument first places a normalized element in a larger
order, where the same kind of constraint can be applied.

For the field classification, two parameters give two powers of
a common unit. Both powers have trace three. Eliminating the common
argument of the complex embeddings bounds the smaller exponent.
The remaining calculation is finite, and Section~\ref{smallcheck}
gives a second way to complete it.

The polynomial application admits two independent readings.
To check the six candidates from Tzermias directly, one may start
with Section~\ref{sextic}. For the bound at all indices, the
rational trace classification in Section~\ref{rec:sec} and the
orbit argument in Section~\ref{fullsym} suffice.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={align=center,font=\small},
box/.style={draw,rounded corners=2pt,inner sep=3pt,text width=4.25cm,minimum height=12mm},
ext/.style={box,draw=citeblue,dashed}, main/.style={box,thick,fill=black!6},
arr/.style={-{Stealth[length=1.8mm]}}]

\node[box] (a0) at (0,0) {Units \ref{lem:units}\\Coefficients \ref{prop:val}};
\node[box] (a1) at (5.1,0) {Signed lifting \ref{lem:lift}\\Table \ref{tab:cert}};
\node[main] (a2) at (10.2,0) {Unity \ref{th:thue}\\Direct proof};
\node[box] (b0) at (0,-1.65) {Traces \ref{rec:trace}\\Units \ref{units}};
\node[box] (b1) at (5.1,-1.65) {Descent \ref{local}, \ref{radical}\\Refinement \ref{exact}};
\node[main] (b2) at (10.2,-1.65) {Theorems \ref{a}, \ref{b}\\Corollary \ref{strongb}};
\node[box] (c0) at (0,-3.3) {Coefficient zeros \ref{nf:c}};
\node[box] (c1) at (5.1,-3.3) {Second plane \ref{nf:second}};
\node[box] (c2) at (10.2,-3.3) {Branch \ref{nf:branchcase}};
\node[ext] (d0) at (0,-4.95) {Yamada \cite{Yam}};
\node[box] (d1) at (5.1,-4.95) {Two angles, \S\ref{nf:field}\\Trace three \ref{nf:pow}};
\node[main] (d2) at (10.2,-4.95) {Field classes \ref{fields}};
\node[box] (e0) at (0,-6.6) {Traces \ref{rec:trace}};
\node[box] (e1) at (5.1,-6.6) {Full symmetry \ref{allindex}};
\node[main] (e2) at (10.2,-6.6) {Degree bound \ref{th:clm}};
\node[ext] (f0) at (0,-8.25) {Tzermias \cite{T1,T2}};
\node[box] (f1) at (5.1,-8.25) {Six matrices \ref{prop:six}};
\node[main] (f2) at (10.2,-8.25) {Prime case of \ref{th:clm}};
\foreach \z in {a,b,c,d,e,f}{
 \draw[arr] (\z0)--(\z1);
 \draw[arr] (\z1)--(\z2);
}
\draw[arr] (b1)--(c1);
\draw[arr] (b2)--(c2);
\end{tikzpicture}
\caption{Dashed inputs are external. Shaded boxes give the main
conclusions. The prime case has its own route via the reduction of
Tzermias. The last two rows are independent of the norm-one analysis.}
\end{figure}
\section{Rational parameters for signed traces}\label{rec:sec}
For $n\in\mathbb Q^\times$ let $t_1,t_2,t_3$ be the roots, with multiplicity, of
$T^3+nT+n$, and write $S_j(n)=\sum_i t_i^j$ for $j\in\mathbb Z$.
\begin{theorem}\label{rec:trace}
For $m\ge2$ the complete list of pairs $(m,n)$ with $S_m(n)=0$ is
\[
 (6,3/2),\quad (8,4),\quad (9,1/3),\quad (10,15/2),\quad (11,1),\quad (13,2).
\]
For $m\ge1$ the complete list with $S_{-m}(n)=0$ is
\[
 (3,-3),\quad (4,-4),\quad (5,-5),\quad (8,-2),\quad (8,-6).
\]
Equivalently the same two lists apply to the power sums of the roots of
$T^3+cT+d$ for $c,d\in\mathbb Q^\times$ upon setting $n=c^3/d^2$.
\end{theorem}
\begin{proof}
Multiplying the roots of the last cubic by $c/d$ gives the normalized
cubic, so vanishing is preserved for either sign of the exponent.

\smallskip\noindent
\emph{Positive powers.}
The product $\prod_i(1-t_i z)$ is $1+nz^2+nz^3$. Taking
$-m[z^m]\log$ of this identity, then expanding $(z^2+z^3)^j$,
gives
\[
 S_m(n)=\sum_{\lceil m/3\rceil\le j\le\lfloor m/2\rfloor}
 \frac{m}{j}\binom{j}{m-2j}(-n)^j .
\]
The coefficients are integers by Newton's identities, or by writing
$m=2j+(m-2j)$ and using the binomial absorption identity. Thus negative
$n$ gives a positive sum. Suppose $n=a/b>0$ is in lowest terms.
Remove the lowest power and write $m=3k+i$ with $0\le i\le2$.

If $i=0$ the constant after removal is $3$, so $a\mid3$.
If $i=1$, divide further by $mk/2$. The normalized coefficient
of $(-n)^j$ is
\[
 \frac{2\prod_{s=1}^{2j}(k-s)\prod_{s=1}^j(k+s)}{(3j+2)!}.
\]
Indeed, the term at the original index $k+1+j$ has unsigned
coefficient $m(k+j)!/((3j+2)!(k-1-2j)!)$. The coefficient at $j=0$
after normalization is one. Each valuation below is taken after
division in $\Q$, so a prime dividing $mk$ causes no obstruction. For any prime $q\ge7$ dividing $a$,
$v_q((3j+2)!)\le(3j+1)/6<j$ for $j\ge1$. If $q=3,5$ and
$q^2\mid a$, use $(3j+1)/2<2j$ for $j\ge2$, and $v_q(5!)=1$
for $j=1$. If $4\mid a$, the two products contain $(2j)!j!$ as
a divisor. The numerator including $a^j$ has valuation at least
$3j+2$ for $j\ge2$ and at least four at $j=1$, exceeding the
denominator valuation. Each forbidden prime would make the normalized
sum one modulo $q$, whence $a\mid30$.
If $i=2$, divide by $m$. The coefficient of $(-n)^j$ is
$\binom{k+j}{3j}/(3j+1)$. For odd $q$ one has
$v_q(3j+1)<j$ for $j\ge1$, by coprimality at three and
$5^j>3j+1$ otherwise. Likewise $v_2(3j+1)<3j$. Hence $a\mid4$.

For even $m$ the leading coefficient in absolute value is two, so $b\mid2$.
For odd $m=2h+1$ it is $m$. Divide by $m(-n)^h$ and write the
coefficient of $(-1/n)^j$ as $\binom{h-j-1}{2j}/(2j+1)$.
For $j\ge1$ the bounds $5^j>2j+1$ and $3^{2j}>2j+1$, together with
oddness of the denominator, imply $b\mid3$. If $b=3$ then $3\mid m$
and $a=1$. Indeed the rational root test gives $b\mid m$ in the odd case,
and $3\mid m$ then implies $a\mid 3$ when $b=3$.
For $b=1$ the numerator belongs to the union of the divisors of
$3,30,4$. For $b=2$ retain its odd members. Together with $1/3$
these restrictions leave the fourteen rows below.

\smallskip\noindent
\emph{Negative powers.}
The numbers $y_i=-1/t_i$ satisfy $y_i^3-y_i^2-1/n=0$.
Put $z=1/n$. Their $m$-th power sum is
\[
 P_m(z)=\sum_{j=0}^{\lfloor m/3\rfloor}
 \frac{m}{m-2j}\binom{m-2j}{j}z^j
\]
by the expansion of $-\log(1-u-zu^3)$. It has integral coefficients by
Newton's identities, constant one and positive coefficients. The rational
root test forces $n=-r$ with $r$ a positive integer. For $r\ge7$,
$y^3-y^2+1/r$ takes alternating signs near $-\infty$, at $0$, $2/3$
and $1$. Its three roots satisfy $x<0<y<w<1$. Since $x+y=1-w>0$,
even the odd power sums are positive. Thus only $1\le r\le6$ remain.

\smallskip\noindent
\emph{Lifting in both directions.}
In the first table take $\xi=bt$ for $t^3+nt+n=0$ and
$\xi^3=-ab\xi-ab^2$. In the second take $\xi=-r/t$ for
$n=-r$, so $\xi^3=r\xi^2-r^2$. Write $Z_j$ for the trace of
multiplication by $\xi^j$ in the corresponding cubic algebra.
The two traces are $b^j S_j(n)$ and $(-r)^j S_{-j}(-r)$.
The second table starts at $j=-1$ since
$Z_{-1}=-\sum_i t_i/r=0$.
In both tables $\xi^d\equiv c\pmod q$ in the integral cubic algebra,
$q\nmid c$, and $I$ contains exactly the indices with $Z_i\equiv0\pmod q$
in $[0,d-1]$ or $[-1,d-2]$, respectively. At each such $i$,
$Z_i=0$ exactly and the last column gives $Z_{i+d}/q\bmod q$.
\[
\begin{array}{r|rrr|l|l}
 n&q&d&c&I&Z_{i+d}/q\\\hline
1&47&46&1&1,11&25,21\\
2&71&70&1&1,13&8,66\\
3&11&10&1&1&3\\
4&79&78&1&1,8&9,46\\
5&61&60&1&1&28\\
6&23&11&22&1&22\\
10&19&18&1&1&18\\
15&283&47&45&1&194\\
30&97&32&1&1&39\\
1/2&19&18&1&1&17\\
3/2&71&35&70&1,6&40,56\\
5/2&31&30&1&1&3\\
15/2&29&28&1&1,10&2,18\\
1/3&131&65&130&1,9&75,21
\end{array}
\qquad
\begin{array}{r|rrr|l|l}
 r&q&d&c&I&Z_{i+d}/q\\\hline
1&59&58&1&-1&41\\
2&13&21&1&-1,8&8,12\\
3&47&46&1&-1,3&23,27\\
4&47&23&46&-1,4&26,33\\
5&53&52&1&-1,5&50,9\\
6&31&30&1&-1,8&24,30
\end{array}
\]
To check each entry with $\xi^3=A\xi^2+B\xi+C$ start at $(1,0,0)$,
iterate $(u,v,w)\mapsto(Cw,u+Bw,v+Aw)$ and take the trace
$3u+Av+(A^2+2B)w$. The two rows of initial traces are
$(3,0,-2ab)$ and $(3,r,r^2)$, respectively, and the cubic gives
the whole recurrence. The script \texttt{trace/verify.py}
checks all 548 and 230 positions, respectively, by both calculations.

Write $\xi^d=c+qW$. In the localization at $q$, the element $\xi$
is invertible since $\xi^d$ reduces to a nonzero scalar. Thus the
signed initial index is permitted. If $i\notin I$, then
$Z_{i+dh}\equiv c^h Z_i\not\equiv0\pmod q$ for $h\ge0$. For $i\in I$
and $h\ge1$ the binomial expansion gives
\[
 \frac{Z_{i+dh}}{qh c^{h-1}}
 \equiv \operatorname{Tr}(\xi^i W)=Z_{i+d}/q\not\equiv0\pmod q.
\]
Indeed terms of order $j\ge2$ have valuation at least
$j-1-v_q(j)\ge1$ since $q$ is odd. This completes the two lists.
\end{proof}

\section{The unity equation in the original order}\label{unity}
We first give a direct proof at value one. It works for positive
and negative exponents and requires only eight finite certificates.
\begin{theorem}[Unity]\label{th:thue}
For every positive integer \(n\),
\[
\{(x,y)\in\Z^2:H_n(x,y)=1\}=
\begin{cases}
\{(1,0),(5,1)\},&n=1,\\
\{(1,0),(-15,-2)\},&n=2,\\
\{(1,0)\},&n\ge3.
\end{cases}
\]
\end{theorem}
\subsection{The norm plane}
Let \(t\) be the real root of \(f(Z)=Z^3+nZ+n\). The derivative is positive on the real axis, and \(-1<t<0\), so the unique real root is not an integer. The monic cubic has no rational root. Put \(K=\Q(t)\) and \(O=\Z[t]\). Define
\[
u=1+t,\quad \alpha=u^{-1}=1+n-t+t^2,\quad
L(a+bt+ct^2)=2b+3c .
\]
The multiplication matrix of \(t\) in the basis \(1,t,t^2\) is
\[
M=\begin{pmatrix}0&0&-n\\1&0&-n\\0&1&0\end{pmatrix}.
\]
In particular \(\det(I+M)=1\). For \(\gamma=2t^2-3t+2n\), expansion gives
\begin{equation}\label{eq:norm}
\N_{K/\Q}(x-\gamma y)=\det(xI-y(2M^2-3M+2nI))=H_n(x,y).
\end{equation}
An element of \(O\) of norm one is a unit of \(O\), since its multiplication matrix is invertible over \(\Z\). The condition \(L(a+bt+ct^2)=0\) is equivalent to \((b,c)=(3y,-2y)\) for a unique integer \(y\). Thus the pairs in Theorem~\ref{th:thue} correspond bijectively to norm-one units in \(\ker L\). The inverse map is
\begin{equation}\label{eq:inverse}
a+bt+ct^2\longmapsto(a-nc,-c/2).
\end{equation}
The relevant order is \(O\), not necessarily the maximal order.
\begin{lemma}\label{lem:units}
The norm-one units of \(O\) are generated by \(v=u\) for \(n\ge2\) and by \(v=-t\) for \(n=1\).
\end{lemma}
\begin{proof}
This is a special case of Nagell's classification as reported by Louboutin \cite[Theorem 3]{Lou}. We give a direct proof. The real value \(\eta\) of a norm-one unit is positive, and its two nonreal conjugates have absolute value \(\eta^{-1/2}\). The embedding of \(O\) into \(\mathbb R\times\mathbb C\) is a discrete lattice, so only finitely many such units have real value in any interval \([1,R]\). As \(\alpha>1\), a least norm-one unit \(\eta>1\) exists. Division by appropriate powers of \(\eta\) shows it generates the norm-one group. Indeed any positive unit can be
scaled by a power of $\eta$ to have real value in $[1,\eta)$, where
minimality leaves only one.

Suppose \(n\ge2\). Since \(-1<t<0\), \(n+1<\alpha<n+3\). Its polynomial is
\[
Z^3-(n+3)Z^2+3Z-1,\qquad
\alpha^{-1}=\alpha^2-(n+3)\alpha+3.
\]
Thus \(\Z[\alpha]=O\), because \(t=\alpha^{-1}-1\). If \(\alpha=\eta^e\) with \(e\ge2\), then \(\Z[\alpha]\subseteq\Z[\eta]\subseteq O\), hence equality holds. The unit \(\eta\) has degree three (a rational positive integral unit is 1). The three differences between its conjugates give
\begin{align*}
n^2(4n+27)=|\operatorname{disc}O|
&\le4\eta^{-1}(\eta+\eta^{-1/2})^4\\
&=4(\eta^{3/2}+2+\eta^{-3/2})^2\\
&\le4(\alpha^{3/4}+2+\alpha^{-3/4})^2.
\end{align*}
The last inequality uses monotonicity on \([1,\infty)\) and \(\eta\le\sqrt\alpha\).
For \(n\ge3\) the bound is less than \(4(n+6)^2<n^2(4n+27)\) (the difference is \(4n^3+23n^2-48n-144=(n-3)(4n^2+35n+57)+27>0\)).
For \(n=2\), using \(3<\alpha<5\), \(5^{3/4}<17/5\), and \(3^{-3/4}<1/2\), it is less than \(4(17/5+2+1/2)^2=3481/25<140\). Both cases contradict the discriminant. Thus \(\alpha\) generates, as does its inverse \(u\).

For \(n=1\), \(\beta=(-t)^{-1}=1+t^2\) satisfies \(\beta^3-\beta^2-1=0\) and \(1<\beta<3/2\). If \(\beta=\eta^e\) with \(e\ge2\), then \(1<\eta<5/4\). Write the minimal polynomial of \(\eta\) as \(Z^3-TZ^2+SZ-1\). Since \(|T-\eta|\le2/\sqrt\eta\), we have \(-1<T<4\), hence \(0\le T\le3\). The polynomial equation gives
\[
S-T=\eta^{-1}-\eta^2+T(\eta-1)
=(\eta-1)(T-\eta-1-\eta^{-1}).
\]
The first expression is greater than \(4/5-25/16>-1\) and the last is negative because \(\eta+1+\eta^{-1}>3\). This contradicts integrality. Thus \(\beta\), or its inverse \(-t\), generates.
\end{proof}

\subsection{A uniform coefficient estimate}
Put \(s_k=s_k(n)=L(u^k)\) for integer \(k\). The polynomial of \(u\) is \(Z^3-3Z^2+(n+3)Z-1\). The initial values \((s_0,s_1,s_2)=(0,2,7)\) and \((s_0,s_{-1},s_{-2})=(0,1,n+5)\) imply the formal power series identities
\begin{equation}\label{eq:gen}
\sum_{k\ge0}s_k z^k=\frac{z(2+z)}{(1-z)^3+nz^2},\qquad
\sum_{k\ge0}s_{-k}z^k=\frac{z(1+2z)}{(1-z)^3-nz}.
\end{equation}
Expanding the second as \(\sum_{j\ge0}n^j z^{j+1}(1+2z)(1-z)^{-3j-3}\) gives \(s_{-k}>0\) for \(k\ge1\).
For \(k\ge1\) expand the first in powers of \(-nz^2/(1-z)^3\). For \(0\le2j\le k-1\) the coefficient of \((-n)^j\) in \(s_k\) is
\begin{equation}\label{eq:coeff}
2\binom{k+j+1}{3j+2}+\binom{k+j}{3j+2}
=\frac{(3k+1)(k+j)!}{(3j+2)!(k-1-2j)!}.
\end{equation}
The second binomial is zero at the boundary \(2j=k-1\). Define
\[
P_j(k)=\prod_{i=1}^{2j}(k-i)\prod_{i=1}^{j}(k+i)
=(2j)!j!\binom{k-1}{2j}\binom{k+j}{j}.
\]
Dividing in \(\Q\) before taking valuations gives
\begin{equation}\label{eq:normalized}
\frac{2s_k}{k(3k+1)}
=1+\sum_{j=1}^{\lfloor(k-1)/2\rfloor}
\frac{2(-n)^jP_j(k)}{(3j+2)!}.
\end{equation}
For even \(k\) with \(3k+1\ge13\) prime, formula \eqref{eq:coeff} reproduces the coefficient of Tzermias \cite[(3.1)]{T2}, scaled by \(3k+1\). The argument below applies to arbitrary positive \(k\).

\begin{proposition}\label{prop:val}
If a prime \(q\ge7\) divides \(n\), or \(q\in\{2,3,5\}\) and \(q^2\mid n\), then for every \(k\ge1\)
\[
\frac{2s_k}{k(3k+1)}\in1+q\Z_q,\qquad
v_q(2s_k)=v_q(k(3k+1)).
\]
In particular, a positive-exponent zero can occur only for \(n\mid30\).
\end{proposition}
\begin{proof}
Legendre's digit formula gives \(v_q(m!)\le(m-1)/(q-1)\). For \(q\ge7\), \(v_q((3j+2)!)\le(3j+1)/6<j\). For \(q=3,5\) the bound \((3j+1)/2\) is less than \(2j\) for \(j\ge2\), and \(v_q(5!)=1\) for \(j=1\). For \(q=2\), with \(4\mid n\), the numerator at \(j=1\) has valuation at least \(1+2+1=4>v_2(5!)\). At \(j\ge2\) the factor \((2j)!j!\) gives \(v_2(P_j(k))\ge j+1\). Thus the numerator valuation is at least \(3j+2\), whereas the denominator valuation is at most \(3j+1\). Every summand after 1 in \eqref{eq:normalized} lies in \(q\Z_q\). This remains true when \(q\mid k(3k+1)\). The positive integers escaping the conditions are precisely the divisors of 30.
\end{proof}

\subsection{Eight finite certificates}
We work with the generator \(v\) of Lemma~\ref{lem:units}. The following version of Skolem's \(p\)-adic method (cf. \cite{ST}) handles every integer exponent.
\begin{lemma}\label{lem:lift}
Let \(q\) be an odd prime. Suppose \(v^d=A+qW\), with \(d>0\), \(A\in\Z\), \(q\nmid A\), and \(W\in O\).
If \(0\le r<d\), \(L(v^r)=0\), and \(D_r=L(v^{r+d})/q\not\equiv0\pmod q\), then
\[
v_q(L(v^{r+dh}))=1+v_q(h)\qquad(0\ne h\in\Z).
\]
If \(L(v^r)\not\equiv0\pmod q\), then \(L(v^{r+dh})\ne0\) for all integers \(h\).
\end{lemma}
\begin{proof}
Reduction modulo \(q\) gives \(A^hL(v^r)\), also for negative \(h\), since \(v\) is a unit and \(A\) is a scalar unit modulo \(q\).
In the zero case \(D_r=L(v^rW)\). Extend \(L\) to \(O\otimes\Z_q\). For \(h\ne0\) the convergent binomial expansion gives
\[
\frac{L(v^{r+dh})}{qhA^{h-1}}=
D_r+\sum_{j\ge2}\frac{q^{j-1}A^{1-j}}{j}
\binom{h-1}{j-1}L(v^rW^j).
\]
Generalized binomial coefficients of integer arguments are integers. Since \(q\) is odd, \(j-1-v_q(j)\ge1\) for \(j\ge2\) and tends to infinity. Hence this series converges for both signs of \(h\), and its value is a \(q\)-adic unit. No unramifiedness assumption on \(O\otimes\Z_q\) is needed.
\end{proof}
\begin{table}[htbp]
\centering
\caption{Certificates for \(n\mid30\). The triple is \(v^d\bmod q^2\) in the basis \(1,t,t^2\). \(R\) lists residues with \(q\mid L(v^r)\). The last column follows the order of \(R\).}
\label{tab:cert}
\begin{tabular}{rrrrcc}
\toprule
\(n\)&\(q\)&\(d\)&\((A,B,C)\)&\(R\)&\(D_r\bmod q\)\\
\midrule
1&47&46&\((941,611,1410)\)&\(0,10\)&\(22,26\)\\
2&73&24&\((4826,73,1971)\)&\(0,4\)&\(10,48\)\\
3&11&10&\((1,44,0)\)&\(0\)&\(8\)\\
5&37&12&\((1284,999,74)\)&\(0\)&\(23\)\\
6&3&3&\((4,6,3)\)&\(0\)&\(1\)\\
10&19&6&\((140,95,266)\)&\(0\)&\(14\)\\
15&3&3&\((4,6,3)\)&\(0\)&\(1\)\\
30&19&6&\((286,19,285)\)&\(0\)&\(9\)\\
\bottomrule
\end{tabular}
\end{table}
\begin{proof}[Proof of Theorem~\ref{th:thue}]
For \(n\nmid30\), Lemma~\ref{lem:units}, positivity from \eqref{eq:gen}, and Proposition~\ref{prop:val} leave only exponent zero. For \(n\mid30\) use Table~\ref{tab:cert}, verified by the explicit operations in Section~\ref{app:cert}. Each row has \(q\nmid A\) and \(q\mid B,C\), so \(v^d=A+qW\) in \(O\) (using the least residue \(A\)). Every listed residue is an exact zero, because \(L(1)=0\) and
\[
(-t)^{10}=3+3t-2t^2\quad(n=1),\qquad
u^4=-7-6t+4t^2\quad(n=2).
\]
Every listed \(D_r\) is nonzero modulo \(q\). Lemma~\ref{lem:lift} proves that no other exponent in any class is a zero, with no bound on its size. Formula \eqref{eq:inverse} gives exactly the pairs claimed.
\end{proof}
\subsection{Reproducing the certificates}\label{app:cert}
Start at \((a,b,c)=(1,0,0)\) and apply the map modulo \(q^2\) given by
\[
(a,b,c)\mapsto
\begin{cases}
(c,-a+c,-b),&n=1,\\
(a-nc,a+b-nc,b+c),&n\ge2.
\end{cases}
\]
This multiplies \(a+bt+ct^2\) by \(v\), using \(t^3=-nt-n\). Step \(d\) gives \((A,B,C)\). Independently \(z_j=L(v^j)\) satisfies
\[
\begin{array}{c|c|c}
& (z_0,z_1,z_2)&z_{j+3}\\\hline
n=1&(0,-2,3)&z_j-z_{j+1}\\
n\ge2&(0,2,7)&z_j-(n+3)z_{j+1}+3z_{j+2}.
\end{array}
\]
The verifier \texttt{verify.py} for the unity equation checks the table by multiplication in the cubic ring, and separately by the scalar recurrence. In particular it verifies all 110 residue positions, the ten exact zeros and the nonzero first lifts. For example \(n=3\) gives \(u^{10}\equiv1+44t\pmod{121O}\). Here \(z_{10}/11\equiv8\pmod{11}\). Lemma~\ref{lem:lift} extends this calculation to the entire exponent class. A second verifier uses exact multiplication matrices, including signed powers, and checks the hypergeometric coefficients below. The standalone script \texttt{verify\_six.py} independently reproduces Table~\ref{tab:six}, checks its Newton sums and tests polynomial remainders over the integers.
\section{Units of a larger cubic order}\label{large}
A representation of a divisor need not itself give a unit in
\(\Z[t]\). Dividing out the appropriate local powers introduces
denominators in the basis \(1,t,t^2\). We choose an order that
allows those denominators and determine its norm-one units before
applying the descent.

Assume $n$ is a positive integer until Section~\ref{nf:field}. Let $t$ be the real root of $T^3+nT+n$. It lies in $(-1,0)$ and is the only real root by strict monotonicity. The monic cubic has no rational root, hence $K=\Q(t)$ has degree three. Put
\[
 u=1+t,\quad \alpha=u^{-1}=n+1-t+t^2,\quad
 C=\prod_{q\mid n}q^{\lfloor e_q/3\rfloor},\quad
 D=\prod_{q\mid n}q^{\lfloor 2e_q/3\rfloor},\qquad e_q=v_q(n).
\]
The enlarged lattice and its discriminant are
\begin{equation}\label{disc}
 \OO=\Z+\Z\,t/C+\Z\,t^2/D,\qquad
 \disc\OO=-R^2(4n+27),\quad R=n/(CD).
\end{equation}
Indeed $C^2\mid D$, $CD\mid n$, $D\mid n$, and $D^2\mid nC$, as follows by writing $e_q=3a+b$ with $0\le b<3$. These four relations put all products of basis elements in the lattice by $t^3=-n(t+1)$ and $t^4=-n(t^2+t)$. The index over $\Z[t]$ is $CD$. Thus the discriminant formula follows from the cubic discriminant. In particular $R$ is the product of the primes for which $3\nmid e_q$. No maximality assertion is needed.

\begin{lemma}\label{units}
The norm-one group of $\OO$ is generated by $u$ if $n$ is not a cube, and by $v=-t/C$ if $n=C^3$.
\end{lemma}
\begin{proof}
All norm-one elements are units by their integral multiplication matrices. If a unit has norm one and real value $\eta$, then $\eta>0$ and its other conjugates have absolute value $\eta^{-1/2}$. The lattice in $\mathbb R\times\mathbb C$ therefore contains finitely many such elements with $1\le\eta\le B$ for each $B>1$. Since $\alpha>1$ has norm one, a least such unit $\epsilon>1$ exists. Division by its powers shows it generates. It has degree three since the only rational norm-one unit is one.
The trace lattice of its powers is a sublattice of $\OO$, whose
discriminant is multiplied by the square of the index. The product of the squared differences between its conjugates gives
\begin{equation}\label{size}
 |\disc\OO|\le|\disc\Z[\epsilon]|
 \le4\epsilon^{-1}(\epsilon+\epsilon^{-1/2})^4
 =4(\epsilon^{3/2}+2+\epsilon^{-3/2})^2.
\end{equation}

\emph{Noncubes.}
Write $\alpha=\epsilon^j$. We have $\alpha=n+1-t+t^2<n+3$ since $-1<t<0$. If $j\ge3$, then $\epsilon^{3/2}\le\sqrt\alpha$ and
\[
 4(4n+27)\le|\disc\OO|
 <4(\sqrt{n+3}+3)^2<4(4n+27).
\]
Here $R\ge2$, and the last inequality follows from $2\sqrt{n+3}<n+5$. If $j=2$, put $\xi=\epsilon^{-1}$, so $\xi^2=u$. Let its minimal polynomial be $Z^3-TZ^2+SZ-1$. Taking traces of $\xi^2$ and $\xi^{-2}$ gives
\[
 T^2-2S=3,\qquad S^2-2T=n+3,\qquad
 n=(T+1)^3(T-3)/4=4a^3(a-2),\quad a=(T+1)/2\in\Z .
\]
The equation of $\xi$ yields
\[
 u^2=\xi^4=(T^2-S)u+(1-TS)\xi+T .
\]
Its left side has coefficient one at $t^2$. Hence the coefficient of $t^2$ in $\xi$ is $1/(1-TS)$, forcing
\[
 |1-TS|=2a^2|2a-3|\mid D .
\]
Positivity of $n$ gives $a\le-1$ or $a\ge3$. The odd number $|2a-3|\ge3$ has a prime divisor $q$. It divides $n$ and cannot divide $a-2$, so $q\mid a$ and $q=3$. Now $v_3(n)=3v_3(a)$, so $v_3(D)=2v_3(a)$, strictly smaller than the required valuation. This excludes squares and proves $j=1$.

\emph{Cubes.}
Here $\OO=\Z[t/C]$, $v=-t/C$, $v^3=1-Cv=u$, and $\beta=v^{-1}=C+v^2=C+\beta^{-2}$. Both $v$ and $\beta$ have norm one. Write $\beta=\epsilon^j$. If $j\ge2$ and $C\ge3$, monotonicity in \eqref{size} gives
\[
 4C^3+27\le4(\beta^{3/4}+2+\beta^{-3/4})^2
 <4\big(3(C+1)/4+5/2\big)^2<4C^3+27.
\]
Indeed $(C+1)^{-1/4}<3/4$ and $C^{-3/4}<1/2$. The last gap is positive at three and increasing thereafter. For $C=1,2$ one has $\beta<9/4$ (at two use $\beta>2$). Then $j\ge2$ would imply $1<\epsilon<3/2$. Write $Z^3-TZ^2+SZ-1$ for its polynomial. Since $|T-\epsilon|\le 2/\sqrt\epsilon$, we have $T\in\{0,1,2,3\}$ and
\[
 -2<\epsilon^{-1}-\epsilon^2+T(\epsilon-1)
 =S-T=(\epsilon-1)(T-\epsilon-1-\epsilon^{-1})<0 .
\]
Here the lower bound follows from $2/3-(3/2)^2>-2$
and $T\ge0$, and the upper bound uses $\epsilon+\epsilon^{-1}>2$.
Thus $S=T-1$. For $T\ge2$ the polynomial at $\epsilon$ is at most $\epsilon(\epsilon-1)^2-1<0$. The cases $T=0,1$ give discriminants $-23,-31$. For $C=2$ both contradict \eqref{size}. For $C=1$ the first is excluded, and $\beta^3-\beta^2-1=0$ shows the second gives $\epsilon=\beta$ by uniqueness of the positive root. This proves the lemma also at one.
\end{proof}

\section{Local descent and the norm plane}\label{descent}
With $t^3=-nt-n$, $u=1+t$ and $\gamma=2t^2-3t+2n$, multiplication by $t$ has columns $(0,1,0)^t,(0,0,1)^t,(-n,-n,0)^t$. Its matrix $M$ gives
\[
 \det(xI-y(2M^2-3M+2nI))=H_n(x,y).
\]
For $z=a+bt+ct^2$ put $L(z)=2b+3c=-\Tr(tz)/n$. On $\Z[t]$, $L(z)=0$ gives $b=3y,\ c=-2y,\ x=a-nc$ uniquely. The trace formula uses $\Tr(t)=0$, $\Tr(t^2)=-2n$ and
$\Tr(t^3)=-3n$. This inverse map requires integral coefficients. In the larger order of this paper we impose $L=0$ first and check integrality of the resulting pairs separately.

Write $\OO_q=\OO\otimes\Z_q$ and take $z=x-\gamma y$ with $\gamma=2t^2-3t+2n$. Thus $\Nm(z)=H_n(x,y)$.
\begin{lemma}\label{local}
Under the assumptions of Theorem~\ref{b}, a solution satisfies $z^3/d\in\OO^\times$. For each $q\mid n$ with $3\mid e$ one has $3\mid f$ and $z/q^{f/3}\in\OO_q^\times$.
\end{lemma}
\begin{proof}
Away from $n$, $d$ is a unit. At a prime dividing $n$ normalize $v_q(q)=1$. Each conjugate of $t$ has valuation $e/3$, since it reduces to zero and $t^3=-n(1+t)$.

Suppose $3\nmid e$. For rational coefficients $a,b,c$ the nonzero terms of $a+bt+ct^2$ have pairwise different valuations modulo one. Their minimum gives the valuation at every conjugate. Thus $\Nm(z)=d$ forces each conjugate of $z$ to have valuation $f/3$. Apply the same minimum argument to $z^3/d$. Its valuation is zero, so all three terms are integral at $q$. This is exactly membership in $\OO_q$ by the two floors in \eqref{disc}.

Now write $e=3h>0$, $w=t/q^h$, $M=n/q^{3h}$. We have $\OO_q=\Z_q[w]$ with $w^3+q^hMw+M=0$. If the reduction is irreducible, writing $z=q^j z_0$ with $z_0\notin q\OO_q$ gives a unit $z_0$ since the quotient is a field. The norm then gives $f=3j$.

For $f\le e$, the congruence $x^3\equiv d\bmod q^e$ gives $3\mid f$ if $f<e$ and $q^{f/3}\mid x$ also if $f=e$. As $\gamma\in q^h\OO_q$, the result follows by taking the norm of $z/q^{f/3}$. Finally if $q=3$ and $e<f\le e+3$, then $3^h\mid x$ and $\gamma\in 3^{h+1}\OO_3$ by its formula. If $x/3^h$ were a unit, $z/3^h$ would have unit norm. Thus $3^{h+1}\mid x$, so $f\ge e+3$ and equality holds. In all cases $z^3/d$ lies locally in the order. Intersecting the coefficient lattices gives global membership, and its norm is one.
\end{proof}

\begin{lemma}[Excluding a residual cube root]\label{radical}
Under the assumptions of Theorem~\ref{b}, if $n$ is not a cube, then
\[
 z=b\,u^k(-t)^s,\qquad b\in\Q_{>0},\quad k\in\Z,\quad s\in\{0,1,2\}.
\]
\end{lemma}
\begin{proof}
Lemmas~\ref{local} and \ref{units} give $z^3/d=u^{3k+s}$. As $(-t)^3=nu$, the quotient $b=z/(u^k(-t)^s)$ has $b^3=d/n^s$. Assume $b$ irrational. It then generates the cubic field. At any prime $q\ne3$ dividing $4n+27$ we have $q\nmid n$, and $b$ is in $\OO_q$ with cube a unit. The basis $1,b,b^2$ has discriminant $-27(b^3)^2$, a unit at $q$. This contradicts \eqref{disc}, since the discriminant of a sublattice is multiplied by the square of its index.

It remains possible that $4n+27=3^\ell$. Then $\ell>3$ and $v_3(n)=3$. By Lemma~\ref{local}, $f=v_3(d)$ is a multiple of three and $z/3^{f/3}$ is a local unit. So is $t/3$. Hence
\[
 b'=3^{s-f/3}b=(z/3^{f/3})u^{-k}(-t/3)^{-s}
\]
lies in $\OO_3$ with cube a unit. Its power basis has discriminant of valuation three, whereas $v_3(\disc\OO)\ge\ell>3$. This contradiction proves rationality. The cube is positive, so $b>0$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{b} and \ref{a}]
The determinant and trace identities above show that the norm plane is given by $\Tr(tz)=0$. In the noncube case Lemma~\ref{radical} and $u=-t^3/n$ reduce it to
\[
 S_{3k+s+1}(n)=0 .
\]
For positive $n$ there are no zeros at negative indices by the positive coefficients of $P_m(1/n)$ in Theorem~\ref{rec:trace}. Index zero gives three and index one gives zero. The only remaining possibilities with positive integral noncube $n$ are $(m,n)=(13,2),(8,4)$. Thus $z/b$ is precisely one of
\[
 1,\qquad u^4=-7-6t+4t^2\ (n=2),\qquad
 -tu^2=4+3t-2t^2\ (n=4).
\]
These correspond to $(1,0),(-15,-2),(12,1)$ respectively. For example, $-tu^2=-t-2t^2-t^3=4+3t-2t^2$ at four.
Each pair is primitive, so integrality of the scaled pair forces $b$
integral by B\'ezout's identity. The three norms before scaling are
$1,1,4$ and scaling multiplies them by $b^3$.

For $n=C^3$, Lemma~\ref{local} at every prime of $n$ gives $d=c^3$ and $z/c\in\OO^\times$ of norm one. Thus $z/c=(-t/C)^j$. The plane is $S_{j+1}(n)=0$. Index one gives $j=0$. For cube parameters the only other case is $n=1$, $j=10$, with $d=1$ and pair $(5,1)$. Substitution verifies all rows. Restricting to $d\mid n$ proves Theorem~\ref{a}, including negative values by odd homogeneity.
In fact for the exceptional rows at two and four, the conditions
$c^3\mid2$ and $4c^3\mid4$ respectively force $c=1$.
\end{proof}
\subsection{An exact valuation test for the first plane}\label{excess}
The alternatives in Theorem~\ref{b} can be relaxed at three. We ask when
the valuation of the norm \emph{alone} guarantees the local conclusion
of Lemma~\ref{local}. This is a question about all pairs over $\Z_q$.
A failure of this uniform implication need not give a global pair at
a prescribed value.

Fix $q\mid n$ with $v_q(n)=3h>0$. Put
\[
 M=n/q^{3h},\qquad c=h+\mathbf{1}_{q=3},\qquad
 g(Z)=q^{-3c}H_n(q^c Z,1).
\]
The coefficients are integral. In fact
\[
 g(Z)= Z^3-2q^{3h-c}MZ^2-9q^{3h-2c}MZ
       -q^{3h-3c}M(2q^{3h}M+27).
\]
Define the set of positive finite valuations
\[
 \mathcal L_q=\{\ell\in\Z_{>0}:\ v_q(g(a))=\ell\text{ for some }a\in\Z_q\}.
\]
Write $[d,\infty)_{\Z}$ for the integers at least $d$.

\begin{proposition}[Valuation criterion]\label{exact}
For an integer $f\ge0$ the following are equivalent.
\begin{enumerate}
\item For every pair $(x,y)\in\Z_q^2$ with $v_q(H_n(x,y))=f$ we have
$3\mid f$ and $(x-\gamma y)/q^{f/3}\in\OO_q^\times$.
\item One has
\[
 f\notin 3c+\mathcal L_q+3\Z_{\ge0}.
\]
\end{enumerate}
For $q\ne3$, $\mathcal L_q$ is empty if $W^3+M$ has no root modulo $q$,
and equals $[1,\infty)_{\Z}$ otherwise. The following rules give
$\mathcal L_3$.
\begin{enumerate}
\item If $h\ge2$, use $\{1\}$ when $M^2\not\equiv1\bmod 9$ and
$[2,\infty)_{\Z}$ otherwise.
\item If $h=1$, put $b=4M+1$, $s=v_3(b)$ and $b_0=b/3^s$.
For $s=0$ use the preceding rule with $b$ in place of $M$.
For $1\le s\le3$ use
\[
\begin{array}{c|c}
\text{condition}&\mathcal L_3\\ \hline
s=1&\{2\}\\
s=2&\{3,4\}\\
s=3,\ b_0\equiv1\bmod3&\{3\}\cup[6,\infty)_{\Z}\\
s=3,\ b_0\equiv-1\bmod3&\{3,6\}.
\end{array}
\]
For $s\ge4$ start with $[2s,\infty)_{\Z}$ and take the union with the
sets below for $1\le k<s-1$.
\[
\begin{array}{c|c}
 2k<s+1&\{3k\}\\
 2k>s+1&\{1+s+k\}\\
 2k=s+1,\ b_0\equiv1\bmod3&\{3k\}\\
 2k=s+1,\ b_0\equiv-1\bmod3&[3k+1,\infty)_{\Z}.
\end{array}
\]
\end{enumerate}
\end{proposition}
\begin{proof}
Remove the common power $q^j$ of $x,y$, decreasing $f$ by $3j$
and leaving the desired divisibility and unit property equivalent.
Write $w=t/q^h$. In the basis $1,w,w^2$ the element
$\gamma/q^c$ has integral coordinates, and its $w$-coordinate
$-3q^{h-c}$ is a unit. For a primitive pair with $v_q(x)<c$,
division of $x-\gamma y$ by $q^{v_q(x)}$ therefore gives a scalar
unit modulo $q$, and $f=3v_q(x)$. Otherwise $y$ is a unit.
Writing $x=q^c a y$ gives
\[
 x-\gamma y=q^c y(a-\gamma/q^c),\qquad f=3c+v_q(g(a)).
\]
The parenthesized element is primitive in the lattice. It is a unit
exactly when its norm is a unit. Hence the property fails exactly at
positive excess, and every indicated failure is realized by taking
$(x,y)=q^j(q^ca,1)$. This proves the equivalence.

We use the following elementary lifting fact. A simple root modulo $q$
of an integral polynomial gives every positive valuation on its residue
class. Indeed, at a root modulo $q^i$, adding $q^i u$ changes the
polynomial modulo $q^{i+1}$ by $q^i u$ times a unit independent of $u$.
One digit continues the root and each other digit stops at valuation
$i$. For $q\ne3$, $g(Z)\equiv Z^3-27M\bmod q$, so all roots are
simple and the substitution $Z=-3W$ gives the stated condition.

At $q=3$, $h\ge2$, one has $g(Z)\equiv Z^3-M\bmod9$.
Only $a\equiv M\bmod3$ can contribute. Choose its representative
$a_0=\pm1$. The value modulo nine is constant on the class. If it
vanishes, $g(a_0+3u)/9$ is integral with linear reduction of slope
$a_0^2$ modulo three by expansion. Thus valuation two occurs away
from its unique residue root and all larger values occur by lifting.
For $h=1$ the change $D=2a+1$ gives
\[
 8g(a)=D^3-3bD^2+3bD-b^2=:L_b(D).
\]
If $s=0$, then $b\equiv-1\bmod3$, and the required class is $D=1+3u$.
The constant term is $1-b^2$. After division by nine when possible,
the reduction is linear of slope $1-b$, a unit. This proves the first
two rules.

If $s>0$, positive valuation requires $3\mid D$. For $k=v_3(D)\ge1$
the four terms have valuations
\[
 3k,\quad 1+s+2k,\quad 1+s+k,\quad 2s.
\]
The value $D=0$ contributes $2s$. For $s=1$ the unique minimum is two.
For $s=2$ it is three at $k=1$ and four at $k\ge2$. At $s=3$ the minimum is three for $k=1$. For $D=9d$,
division by $3^6$ gives the reduction $d^3+b_0d-b_0^2$.
It has a simple root if $b_0\equiv1$ and none otherwise.
For $s\ge4$ and $D=3^{s-1}d$, division by $3^{2s}$ gives the
linear reduction $b_0d-b_0^2$. This accounts for every value at
least $2s$. In the remaining range $1\le k<s-1$ the minimum is between
$3k$ and $1+s+k$. At equality, put $D=3^kd$ for a unit $d$.
After division by $3^{3k}$ the reduction is $d^3+b_0d$.
It is nonzero on units for $b_0\equiv1$, and has two simple unit
roots for $b_0\equiv-1$. The lifting fact gives exactly the last rule.
\end{proof}

\begin{corollary}\label{strongb}
The classification of Theorem~\ref{b} holds if its local alternatives
are replaced at every $q$ with $3\mid v_q(n)$ by the second condition
of Proposition~\ref{exact}. In particular, for $n=27$ and $f\ge0$ with
$f\notin7+3\Z_{\ge0}$, the equation $H_{27}(x,y)=3^f$ has precisely
the solution $(3^{f/3},0)$ when $3\mid f$, and no solutions otherwise.
\end{corollary}
\begin{proof}
By equivalence the first condition supplies exactly the unit used in
Lemma~\ref{local}, hence also in the proof of Lemma~\ref{radical}.
All further steps are unchanged. For $n=27$, $h=1$, $b=5$, and
$b^2\not\equiv1\bmod9$, giving $\mathcal L_3=\{1\}$.
At the excluded exponents $(0,-3^j)$ indeed has value $3^{7+3j}$.
\end{proof}
\section{The second norm plane and the branch divisor}\label{nf:branch}
Put $B=4n+27$ in this section. The following second cubic is useful
at primes of $B$.
\[
 J_n(a,b)=a^3+nab^2-nb^3=\operatorname{N}(a+bt).
\]
For $\gamma=2t^2-3t+2n$, the identity
$(2\gamma+9)t=2n-3\gamma$ gives
\begin{equation}\label{nf:map}
 H_n(9a+2nb,-2a+3b)=B^2J_n(a,b).
\end{equation}
Indeed $\operatorname{N}(2\gamma+9)=H_n(9,-2)=B^2$.
The substitution has determinant $B$ and its image is precisely the
lattice $B\mid 2x+9y$, since $B$ is odd and $2x+9y=Bb$.

\begin{lemma}\label{nf:c}
Let $c_j$ be the coefficient of $t^2$ in $t^j$ in the rational basis
$1,t,t^2$. For positive integral $n$ and $j\in\Z$, the full list of
zeros consists of $j=0,1,3$ and
\[
 (n,j)=(1,8),(3,10),(6,12).
\]
\end{lemma}
\begin{proof}
The negative powers of $t$ have nonzero coefficient since
$-1/t=1+t^2/n$ satisfies $V^3=V^2+1/n$, and the coefficients at
indices one and two of its positive powers are both $1/n$.
For $j\ge2$ put $l=j-2$. The generating series of $c_{l+2}$ is
$(1+nz^2+nz^3)^{-1}$. With $a=\lceil l/3\rceil$ and $s=3a-l$ this gives
\[
 c_{l+2}=(-n)^a\sum_{r\ge0}\binom{a+r}{3r+s}(-n)^r .
\]
The term at zero is nonzero except for $l=1$. For $s=0$ a zero
requires $n=1$. For $s=1,2$, after division by the leading term the
coefficient of $(-n)^r$ equals
\[
 \frac{s!}{(3r+s)!}
 \prod_{i=1}^{r}(a+i)\prod_{i=0}^{2r-1}(a-s-i).
\]
The products are divisible by $r!(2r)!$. For $s=1$ a prime $q\ge5$
dividing $n$ gives positive valuation at every $r\ge1$ after
multiplication by $n^r$ since $v_q((3r+1)!)\le3r/4$.
If $9\mid n$ use $3r/2<2r$ and if $8\mid n$ use
$v_2((3r+1)!)\le3r$ with the factor $(2r)!$. Thus $n\mid12$.
For $s=2$ a prime $q\ge7$ gives $(3r+1)/6<r$.
For $q=3,5$ with $q^2\mid n$ use $(3r+1)/2<2r$ for $r\ge2$
and $v_q(5!)=1$ at $r=1$. If $4\mid n$ the numerator has
valuation at least $3r+2$ for $r\ge2$, and at least four at $r=1$.
Both exceed $v_2((3r+2)!)$. Thus $n\mid30$.

In the remaining rows $t^d$ reduces to a scalar unit modulo $q$.
The indices $I$ give exactly the zeros of $c_i$ modulo $q$ in
$[0,d-1]$. They are exact zeros and the last entries give
$c_{i+d}/q$ modulo $q$ in order.
\[
\begin{array}{r|rr|l|l}
n&q&d&I&\text{lifts}\\ \hline
1&7&19&0,1,3,8&4,6,4,2\\
2&157&39&0,1,3&33,4,83\\
3&137&34&0,1,3,10&73,2,49,112\\
4&3&8&0,1,3&2,2,2\\
5&29&35&0,1,3&7,27,4\\
6&41&40&0,1,3,12&37,33,31,38\\
10&37&36&0,1,3&16,26,24\\
12&31&15&0,1,3&21,26,25\\
15&31&40&0,1,3&11,3,7\\
30&19&18&0,1,3&15,1,14
\end{array}
\]
Each row is checked by iterating $(a,b,c)\mapsto(-nc,a-nc,b)$ from
$(1,0,0)$. For $t^d=C+qW$ and $i\in I$, the coefficient of $t^2$ in
$t^{i+dh}$ divided by $qhC^{h-1}$ reduces to $c_{i+d}/q$ for
$h\ge1$ by the ordinary binomial expansion, since $r-1-v_q(r)>0$
for $r\ge2$. This completes the proof.
\end{proof}

\begin{theorem}\label{nf:second}
Let $d>0$ be supported on the primes of $n$.
At each $q\mid n$ with $3\mid e=v_q(n)$ suppose either $v_q(d)\le e$
or $T^3+n/q^e$ is irreducible modulo $q$. All representations
$J_n(a,b)=d$ are positive integral multiples of the following pairs,
retaining a multiple $c$ only when its value is the indicated value
times $c^3$.
\[
\begin{array}{c|r r|r}
n&a&b&J_n(a,b)\\\hline
\text{all}&1&0&1\\
\text{all}&0&-1&n\\
\text{all}&1&1&1\\
1&-2&-3&1\\
3&9&11&3\\
6&-23&-26&1
\end{array}
\]
\end{theorem}
\begin{proof}
Put $z=a+bt$. The proof of Lemma~\ref{local} gives $z^3/d\in\OO^\times$.
Indeed the only part depending on the original plane is replaced by
$a^3\equiv d\bmod q^e$ and $t\in q^{e/3}\OO_q$ when $3\mid e$.
At such primes $3\mid v_q(d)$ and $z/q^{v_q(d)/3}$ is a local unit.
The argument of Lemma~\ref{radical} therefore applies without change
to noncubes. For cubes, $d$ is a cube and $z/d^{1/3}$ is a norm-one
unit of $\OO$. By Lemma~\ref{units} in either case $z$ is a positive
rational multiple of $(-t)^j$ for some integer $j$.
Lemma~\ref{nf:c} gives the list after removing the content of each pair.
In the three exceptional rows $(-t)^j$ equals the element of the
displayed pair times $1,27,1296$, respectively. Primitivity of the
listed pairs forces every integral multiple in the rational line to
have integral multiplier.
\end{proof}

\begin{corollary}\label{nf:branchcase}
Suppose $B=4n+27$ is squarefree, $3\nmid n$, and $3\nmid v_q(n)$
at all $q\mid n$. Among primitive pairs with $H_n(x,y)=\lambda>0$
and $\lambda^2\mid n^3B^5$, those with $B\mid\lambda$ are exactly
\[
 (9,-2),\quad (-2n,-3),\quad (2n+9,1),\quad
 (-24,-5)\ \text{if } n=1 .
\]
When $B$ is prime, the entire list is obtained by adding the primitive
pairs in Theorem~\ref{b} with positive value under the same conditions.
\end{corollary}
\begin{proof}
Writing $\delta=2x+9y$ gives
\[
 8H_n=\delta^3-B\delta^2 y+9B\delta y^2-B^2y^3.
\]
For every $q\mid B$ we have $q\mid\delta$ if $q\mid\lambda$.
Thus in the stated branch $B\mid\delta$. By \eqref{nf:map} we obtain
an integral pair $(a,b)$ with $J_n(a,b)=\lambda/B^2$.
Since $v_q(\lambda)\le2$ for $q\mid B$, this value is supported on $n$.
A nontrivial common divisor of $a,b$ would divide $x,y$. Apply
Theorem~\ref{nf:second} and substitute. The conditions $3\nmid n$ discard the rows at three and six. All the displayed images are
primitive and meet the square divisibility. For $(-2n,-3)$
use $3\nmid n$, and the other three gcds are one directly.
The corresponding values in order are $B^2,nB^2,B^2,B^2$. If $B$ is prime, the
remaining values are supported on $n$.
\end{proof}

\section{Powers with trace three}
We now turn from values of the binary form to coincidences of
fields. If a second parameter comes from a power of the particular
unit \(1+t_n\), its trace must be three. This section determines
all such powers. In a common field the two distinguished units
can instead be powers of a third unit, a possibility addressed
in Section~\ref{nf:field}.

For integral $n>0$ let $t_n$ be the real root of $T^3+nT+n$ and set $u_n=1+t_n$ as in Section~\ref{large} with the parameter shown. We call $m\ne0,n$ a partner of $n$ when $K_m=K_n$. For each integer $\lambda\ge2$ we have the finite identity
\begin{align}
 \frac{\sum_i(1+t_i)^\lambda-3}{-n\lambda^2(\lambda-1)/2}
 &=1+\sum_{r\ge1}
 \frac{2(-n)^r}{(r+1)(3r+2)!}
 \prod_{s=2}^{2r+1}(\lambda-s)
 \prod_{s=1}^r(\lambda+s).\label{nf:series}
\end{align}
To verify it, for positive integral $l$ expand
$-\log((1-z)^3+nz^2)$ and take $l$ times the coefficient of $z^l$.
The coefficient of $(-n)^i$ in the resulting trace for $i\ge1$ is
$l\binom{l+i-1}{3i-1}/i$. Dividing by the term with $i=1$ gives the formula with $\lambda=l$. The sum terminates since the first product eventually vanishes. In particular if $e=v_q(n)$ the valuation of the $r$-th correction is at least $re-(4r+1)/(q-1)$ by Legendre's formula and $v_q(r+1)\le r/(q-1)$.
\begin{theorem}[The powers with trace three]\label{nf:pow}
For $n\ge1$ and $k\in\Z$ one has
$\operatorname{Tr}(u_n^k)=3$ exactly for $k=0,1$ and the additional rows
\[
\begin{array}{r|r|r}
 n&k&\operatorname{Tr}(u_n^{-k})-3\\\hline
 1&11&300763\\
 2&13&208974222\\
 4&8&3456000\\
 12&4&48000\\
 30&6&1270423980
\end{array}
\]
Thus the table gives all possible partners when $u_m$ belongs to the
cyclic group generated by $u_n$.
\end{theorem}
\begin{proof}
For $k<0$ the expansion of $-\log((1-z)^3-nz)$ gives a trace
strictly greater than three. For $k\ge2$ use the finite form of
\eqref{nf:series}. If $q\ge7$ divides $n$ or $25\mid n$, every
summand after one is divisible by the indicated prime, by the preceding estimate. For $9\mid n$ and $r\ge2$ the two products in
\eqref{nf:series} together are divisible by $(2r)!r!$, gaining at
least one factor of three beyond the lower bound $-1/2$. At $r=1$
the denominator $2\cdot5!$ has valuation one at three. For $8\mid n$
and $r\ge2$ the numerator has valuation at least
$1+3r+r+2v_2(r!)$ since $v_2((2r)!)=r+v_2(r!)$.
The denominator has valuation at most $3r+1+v_2(r+1)$ and
$v_2(r+1)\le r$. At $r=1$ the numerator has valuation at least five
against four in the denominator. This leaves $n\mid60$.

Put $T_i=\operatorname{Tr}(u_n^i)-3$. The columns below give an odd
prime $q$, a period $d$ with $u_n^d\equiv1\bmod q$, the exact set $I$
of zeros of $T_i\bmod q$ for $0\le i<d$, and the first lifts
$T_d/q^2$, followed by $T_{i+d}/q$ for the positive indices in $I$,
all modulo $q$.
\[
\begin{array}{r|rr|l|l}
n&q&d&I&\text{lifts}\\\hline
1&47&46&0,1,11&2,28,38\\
2&71&70&0,1,13&22,24,51\\
3&11&10&0,1&7,9\\
4&71&21&0,1,8&12,58,25\\
5&241&80&0,1&111,25\\
6&23&11&0,1&8,3\\
10&37&12&0,1&11,36\\
12&31&15&0,1,4&27,14,19\\
15&283&47&0,1&50,145\\
20&41&20&0,1&19,7\\
30&97&32&0,1,6&86,20,26\\
60&83&82&0,1&42,41
\end{array}
\]
All $T_i$ in the listed sets are zero over the integers. Each entry
follows by iterating $(a,b,c)\mapsto(a-nc,a+b-nc,b+c)$ from
$(1,0,0)$ and taking $3a-2nc-3$. The partner column follows from
the cubic of $u_n^{-1}$.

Write $u_n^d=1+qW$. For $r>0$ set
$W_r=(u_n^{dr}-1)/(qr)$, integral at $q$ and congruent to $W$ modulo
$q$ by binomial expansion. For $i>0$ in $I$ we have
$T_{i+dr}/(qr)=\operatorname{Tr}(u_n^i W_r)$, a unit by the table.
At $i=0$ the norm identity supplies the additional order of vanishing.
Writing $E_2$ for the second elementary symmetric function of conjugates,
\[
 T_{dr}/(qr)^2=-E_2(W_r)-qr\operatorname{N}(W_r)
 \equiv T_d/q^2\pmod q .
\]
This rules out all later indices. Finally $u_n^k$ in each extra row
has trace three and norm one, so $u_n^k-1$ satisfies $T^3+mT+m=0$
with $m$ in the partner column. Its cubic field has degree three and
therefore equals the original one.
\end{proof}

\section{Exhaustion of coincident splitting fields}\label{nf:field}
\begin{proof}[Proof of Theorem~\ref{fields}]
For an integer $n\ge-6$, $n\ne0$, the discriminant is $-n^2(4n+27)<0$. A rational root $t$ would be integral and $t+1\mid t^3$, leaving only $t=0,-2$ and $n=0,-8$. Hence the group is $S_3$. A common splitting field forces the other parameter to give another irreducible cubic with one real root, so it is in the same range. The real roots belong to the same cubic subfield, fixed by complex conjugation. Conversely isomorphic cubic fields have equal normal closures inside $\overline{\Q}$.

In this real subfield the norm-one units of the maximal order form an infinite cyclic group by the lattice argument of Lemma~\ref{units}. The norm-one unit $u_n=1+t_n$ satisfies $\Tr u_n=3$, $\Tr u_n^{-1}=n+3$. Its real value is below one exactly for positive $n$. For two distinct parameters absorb the gcd of the two exponents into a generator or its inverse. Thus $u_n=v^j,\ u_m=v^k$ with $0<v<1$, $\gcd(j,k)=1$, $j,k\ne0$. Conversely, any nonzero power with trace three gives a parameter by subtracting three from the inverse trace. Indeed its norm is one and its degree is three, as its real value is different from one. Translation by $-1$ gives precisely the required cubic.

\smallskip\noindent\emph{Step 1. The small real embedding.}
Write $B=v^{-1}$ and $v_2,v_3=\sqrt B e^{\pm i\theta}$ for the nonreal conjugates. Put $T=\Tr v$, $S=\Tr v^{-1}$. Here $v$ has degree three since a rational integral unit in $(0,1)$ is impossible. The polynomial of $v$ is $X^3-TX^2+SX-1$, so
\[
 T<S,\qquad \Delta=T^2 S^2-4(T^3+S^3)+18TS-27<0,
 \qquad |S-B|\le 2/\sqrt B,\quad |T|\le1+2\sqrt B .
\]
Indeed $1-T+S-1>0$ by evaluation at $1$,
and the bounds follow by summing conjugates of $v$ and $v^{-1}$.
In particular $S\ge0$ since $B-2/\sqrt B>-1$. We have $B>13/10$. For $B\le5$ one need only run through $0\le S\le7$, $-6\le T\le6$. Whenever $T<S$ and $\Delta<0$, substitution gives $13^3-10\cdot13^2 S+100\cdot13T-1000<0$, proving the assertion by uniqueness of the real root of the reciprocal. In particular $\log B>1/4$ by
$\log(13/10)>2(13-10)/(13+10)$.

\smallskip\noindent\emph{Step 2. A uniform cutoff for positive powers.}
Let $l>0$ have $\Tr(v^l)=3$. The quotient $\alpha=v_2/v_3$ has six distinct conjugates, namely the ordered ratios. Indeed the group is $S_3$ and their absolute values are $1,B^{3/2},B^{-3/2}$ twice each, with distinct elements in each pair. For the unit-modulus pair equality would require $v_2=-v_3$, giving $T=v$, impossible. Thus $\alpha$ is a nontorsion algebraic unit of height $(\log B)/2$. Interchange $v_2,v_3$ if necessary so that $\arg(\alpha)\in(0,\pi)$. Take the nearest odd integer $c$ to $l\arg(\alpha)/\pi$. We have $1\le c\le l+1$ and
\[
 |1+\alpha^l|=(3-B^{-l})B^{-l/2},\qquad
 0<|l\log\alpha-c\pi i|\le(3\pi/2)B^{-l/2}.
\]
The second bound uses the chord inequality on an arc of length at most $\pi$.
Apply Yamada \cite[Theorem 1.2, (1.14)]{Yam} with $b_1=2c,b_2=l,D=3$ and
\[
 A_*=9\pi+3\log B,\quad b'=2c/A_*+l/(9\pi),\quad
 H=\max\{17,3,3(\log b'+2.96)+0.01\}.
\]
The logarithm of the absolute value is greater than $-(2.76701 A_*+0.12945)H^2$. If $l\ge2\,000\,000$ then $b'<l/8$ and $H<3(\log l+1)$. Dividing the combined inequalities by $(\log B)/2$ yields
\[
 l<13+650\cdot9(\log l+1)^2<l.
\]
For the constants put $x=\log B>1/4$. Then
\[
 \frac{2\log(3\pi/2)}{x}<13,\qquad
 \frac{2(2.76701 A_*+0.12945)}x
 <2\{2.76701(36\pi+3)+4(0.12945)\}<650 .
\]
Indeed $\pi<22/7$ and $\exp(13/8)>33/7$ by the first eleven
Taylor terms. Also $b'\le(3l+2)/(9\pi)<l/8$ and
$2.96+0.01/3-\log 8<1$. The last comparison in the contradiction
holds at the left endpoint since $\log(2\,000\,000)<15$ and
$13+5850\cdot16^2<2\,000\,000$. The derivative
$11700(\log l+1)/l$ is then below one and decreasing. Hence $l<2\,000\,000$.

\smallskip\noindent\emph{Step 3. Two distinct powers constrain the smaller one.}
Suppose $0<j<k$. For $l=j,k$ put
\[
 \delta_l=(3-B^{-l})/(2B^{l/2}),\qquad \beta_l=\arcsin\delta_l .
\]
The function $(3-x^{-1})/(2\sqrt x)$ is strictly decreasing from one for $x>1$. Thus $0<\beta_k<\beta_j<\pi/2$. From $\cos(l\theta)=\delta_l$ we get $l\theta=(2r_l+1)\pi/2\pm\beta_l$ for integers $r_l$. Eliminate $\theta$. A signed combination of $k\beta_j$ and $j\beta_k$ lies in $(\pi/2)\Z$ and cannot vanish since $k\beta_j>j\beta_k$. Consequently
\[
 \pi/2\le k\beta_j+j\beta_k\le \pi k\delta_j,
 \qquad B^{j/2}<3k<6\,000\,000,\quad j\le125 .
\]
Here we used $\arcsin z\le\pi z/2$ by convexity,
and $j<8\log(6\,000\,000)<125$. For $j=1$ Theorem~\ref{nf:pow} applies. For the remaining cases write $L=6\,000\,000$.
\begin{itemize}
\item For $j=2$, $S=(T^2-3)/2$ with $T$ odd and $|T|\le5001$, since $B<L$.
\item For $j=3$, $T(T^2-3S)=0$ and $S\le33023$ since $B<L^{2/3}<33020$. If $T=0$, the traces of $v^k$ for $3\nmid k$ are multiples of $S$ by the recurrence modulo $S$ starting at $3,0,-2S$. Hence $S\mid3$, since $\gcd(k,3)=1$ and $S>T$. For the counts below we retain all $1\le S\le3$ in this subcase, including the redundant value two.
\item For $4\le j\le125$, $B<\sqrt L$, so $S\le2453$, $|T|\le102$.
\end{itemize}

\smallskip\noindent\emph{Step 4. Exact finite test and signs.}
For each pair $(T,S)$ satisfying the range, $T<S$ and $\Delta<0$, compute
\[
 U_0=3,\ U_1=T,\ U_2=T^2-2S,\qquad U_i=TU_{i-1}-SU_{i-2}+U_{i-3}.
\]
Keep $U_j=3$ and $\max(1,S-2)^j\le L^2$. The nonzero counts are
\[
\begin{array}{c|rrrrrrrrrr}
j&2&3&4&5&6&8&11&12&13&33\\ \hline
\#&3461&210&8&1&20&5&1&1&1&1
\end{array}
\]
For $j<0$ a trace of three forces $B^{-j}\le 3+2B^{j/2}<5$, so $-j\le6$. Swap $S,T$ in the recurrence for negative powers and test the small rectangle of Step 1. The only triples $(T,S,j)$ are
\[
 (t,3,-1)\ (-3\le t\le2),\quad (-1,0,-3),\quad(-1,1,-2).
\]
No two have the same $(T,S)$, excluding a pair of negative exponents.

For all $3709+8$ retained triples, iterate the same recurrence modulo $2^{64}$, testing $1\le k\le2\,000\,000$, $k>j$, $\gcd(j,k)=1$ and $U_k\equiv3$. The table below lists all survivors. Computing the last two columns over $\Z$ also gives $U_k=3$ exactly in each case.
\[
\begin{array}{rr|rr|rr}
 T&S&j&k& U_{-j}-3&U_{-k}-3\\\hline
-3&3&-1&2&-6&12\\
-3&3&-1&3&-6&54\\
-3&3&-1&8&-6&48000\\
-3&3&2&3&12&54\\
-3&3&3&8&54&48000\\
-2&3&-1&5&-5&625\\
-1&3&-1&4&-4&128\\
0&3&-1&3&-3&27\\
1&3&-1&8&-2&3456
\end{array}
\]
No true equality can be lost under reduction. For every surviving
$(T,S)$ the polynomial $X^3-TX^2+SX-1$ has a unique real root
in $(0,1)$ by $T<S$ and $\Delta<0$. It is irreducible, since its only
possible rational roots are $\pm1$. The two powers therefore supply
actual cubic fields with the same normal closure. The first five
rows and the pair $\{12,48000\}$ give all six pairs of the
four-element class. Together with the five rows of Theorem~\ref{nf:pow} this proves the assertion.
\end{proof}

\subsection{A second, shorter verification of the last step}\label{smallcheck}
We give an alternative to the long scan in Step 4. The bound of
Step 2 is used to limit the smaller exponent in Step 3. Once that
list is known, we can certify all remaining exponents by small lifts.

If $j=2$ write $T=2a-1$ so $S=2a^2-2a-1$. The value $a=0$
would give $T=S$, hence $a\ne0$. Modulo $a$ the characteristic
polynomial is $(X-1)(X+1)^2$. The recurrence, or direct substitution
of the first three terms, gives $U_i\equiv1+2(-1)^i\bmod a$.
A coprime $k$ is odd, so $U_k=3$ requires $a\mid4$.
If $j=3$ and $T\ne0$, write $T=3a$, $S=3a^2$. Modulo $a$
the recurrence repeats the values $3,0,0$.
Thus $3\nmid k$ forces $a\mid3$. For $T=0$ impose $S\mid3$
as in Step 3. These filters leave $55$ triples on $46$ cubics.

For each such cubic Table~\ref{exponents} gives a prime $q$, an
exponent $d$ with $v^d\equiv1\bmod q$, the full list $I$ of
trace-three positions modulo $q$ on $[\min I,\min I+d-1]$,
and the nonzero lifts in the same order. The lifts at $i\in I$ are
\[
 (U_{i+d}-3)/q^{\,1+\mathbf{1}_{i=0}}\pmod q.
\]
All $U_i=3$ for the listed indices over $\Z$. To verify the table
start with $(1,0,0)$ and iterate
\[
 (a,b,c)\mapsto(c,a-Sc,b+Tc),\qquad
 U_i=3a+Tb+(T^2-2S)c .
\]
For negative indices evaluate the trace by swapping $S,T$.
These instructions check a total of $2071$ residue positions.
For $i\in I$ and $r>0$, apply the argument with $W_r$ in
Theorem~\ref{nf:pow}, now with $v$ in place of $u_n$. It applies
also for $i<0$ because $v$ is a unit and gives
\[
 v_q(U_{i+dr}-3)=(1+\mathbf{1}_{i=0})(1+v_q(r)).
\]
For every other $i$ the reduction already excludes equality. Since
$\min I\le0$, this gives every positive solution. Keeping the coprime
pairs with $k>\max(0,j)$ recovers precisely the nine rows of Step 4.

\begin{table}[p]
\centering\small
\caption{Certificates for a second exponent of trace three.}\label{exponents}
\begin{tabular}{rr|rr|l|l}
\toprule
$T$&$S$&$q$&$d$&$I$&lifts\\ \midrule
-25&183&11&10&$0,4$&$5,3$\\
-25&1067&83&82&$0,4$&$58,29$\\
-18&162&173&172&$0,6$&$118,8$\\
-16&128&61&60&$0,6$&$26,37$\\
-14&98&83&82&$0,6$&$54,47$\\
-12&72&89&88&$0,6$&$38,15$\\
-10&50&71&35&$0,6$&$31,49$\\
-9&27&61&10&$0,3$&$13,53$\\
-9&39&11&10&$0,2$&$10,6$\\
-8&32&103&51&$0,6$&$89,100$\\
-6&18&41&40&$0,6$&$20,16$\\
-5&7&23&11&$0,4$&$9,18$\\
-5&11&7&12&$0,2$&$3,4$\\
-5&43&107&53&$0,4$&$35,95$\\
-4&8&11&10&$0,6$&$8,2$\\
-3&3&31&30&$-1,0,2,3,8$&$2,27,14,1,19$\\
-2&2&41&40&$0,6$&$31,16$\\
-2&3&53&52&$-1,0,5$&$45,44,35$\\
-1&0&59&58&$-3,0$&$18,57$\\
-1&1&47&46&$-2,0,8$&$30,21,30$\\
-1&3&47&23&$-1,0,4$&$30,21,30$\\
-1&5&61&20&$0,6$&$13,53$\\
0&1&47&46&$0,3,33$&$42,25,44$\\
0&3&47&46&$-1,0,3$&$28,5,27$\\
1&3&13&21&$-1,0,8$&$4,2,6$\\
2&3&59&58&$-1,0$&$54,41$\\
2&6&137&136&$0,12$&$118,103$\\
2&14&41&120&$0,6$&$10,1$\\
3&4&47&46&$0,1,11$&$2,28,38$\\
3&5&71&70&$0,1,13$&$22,24,51$\\
3&7&71&21&$0,1,8$&$12,58,25$\\
3&15&31&15&$0,1,4$&$27,14,19$\\
3&33&41&35&$0,1,6$&$30,22,31$\\
4&8&31&20&$0,6$&$17,6$\\
6&18&61&60&$0,6$&$28,37$\\
7&13&71&70&$0,8$&$60,38$\\
7&23&41&40&$0,2$&$33,7$\\
8&32&17&16&$0,6$&$3,11$\\
9&27&37&36&$0,3$&$19,36$\\
10&50&67&66&$0,6$&$20,48$\\
12&72&29&28&$0,6$&$10,7$\\
14&98&23&11&$0,6$&$14,12$\\
16&128&89&44&$0,6$&$7,49$\\
18&162&11&10&$0,6$&$6,2$\\
23&155&71&35&$0,4$&$60,38$\\
23&903&53&26&$0,4$&$1,46$\\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\section{Sextic factors and trace zeros}\label{sextic}
For \(m\ge1\) put
\[
F_m(X)=X^m+1+(-1-X)^m,\qquad
Q_n(X)=A(X)^3+nB(X)^2,
\]
where \(A(X)=X^2+X+1\) and \(B(X)=X(X+1)\). For odd \(m\), \(F_m\) is the negative of the unreduced CLM polynomial. For even \(m\) it has the plus-sign convention (cf. \cite{KH}).

\subsection{Reciprocal cubic transformation}
The reciprocal transform is classical (see \cite[Chapter 4]{Iri} for its use with CLM polynomials). In the present family the reciprocal sextic is related to the defining cubic by
\begin{equation}\label{eq:reciprocal}
Q_n(X)=X^3 f(X+1+X^{-1}),\qquad f(Z)=Z^3+nZ+n.
\end{equation}
Indeed, writing \(Z=A(X)/X\) and clearing denominators yields
\(A^3+nX^2(A+X)=A^3+nB^2\), since \(A+X=(X+1)^2\).
Equivalently, the usual reciprocal variable \(Y=X+X^{-1}\) gives
\[
X^{-3}Q_n(X)=Y^3+3Y^2+(n+3)Y+2n+1=f(Y+1).
\]
This is an identity of Laurent polynomials, with \(Q_n(0)=1\).
For $n>0$, if \(t_i,t_j,t_\ell\) are the three roots of \(f\) in any order, they are
distinct and nonzero. Vieta's formulas give
\[
\frac{t_i}{t_j}+1+\frac{t_j}{t_i}
=\frac{-n}{t_it_j}=t_\ell .
\]
Thus every ratio \(t_i/t_j\) with \(i\ne j\) is a root of \(Q_n\).

\subsection{Independent elimination of the six candidates}
The following proof uses only Newton sums, integer matrices and elementary
valuations. It does not require the preceding unit calculations.

\begin{proposition}\label{prop:six}
For every \(n\in\{3,5,6,10,15,30\}\) and every integer \(k\ge1\),
\[
Q_n\nmid F_{3k+1}\quad\text{in }\Q[X].
\]
\end{proposition}
\begin{proof}
Define \(b_k=(-n)^{-k-1}\sum_{i=1}^3t_i^{3k+1}\) for \(k\ge0\).
Since \(t_i^3=-n(1+t_i)\), this is
\(-n^{-1}\sum_i t_i(1+t_i)^k\). Newton's identities give
\(\sum_i t_i=0\), \(\sum_i t_i^2=-2n\), \(\sum_i t_i^3=-3n\).
The numbers \(1+t_i\) satisfy \(Z^3-3Z^2+(n+3)Z-1=0\).
Consequently
\[
(b_0,b_1,b_2)=(0,2,7),\qquad
b_{k+3}=3b_{k+2}-(n+3)b_{k+1}+b_k .
\]
In particular \(b_k\) is integral. Write
\[
C_n=\begin{pmatrix}0&1&0\\0&0&1\\1&-(n+3)&3\end{pmatrix},
\quad w=(0,2,7)^T,\quad e=(1,0,0)^T.
\]
Then \(b_k=e^T C_n^k w\). Table~\ref{tab:six} records direct
matrix computations. In every row \(q\) is odd, \(a\ne0\pmod q\),
\(C_n^d\equiv a I\pmod q\), and
\(D=b_d/q\not\equiv0\pmod q\).
To reproduce the table, start with \(M=I\), record
\(e^TMw\bmod q\), and replace \(M\) by \(C_nM\bmod q^2\) a total
of \(d\) times. Read \(a=M_{11}\bmod q\) at the final step and
\(D=(e^TMw)/q\bmod q\). This requires only integer arithmetic.

\begin{center}
\refstepcounter{table}\label{tab:six}
\textbf{Table \thetable.} Independent companion-matrix certificates.\par\smallskip
\begin{tabular}{rrrrrl}
\toprule
\(n\)&\(q\)&\(d\)&\(a\)&\(D\bmod q\)&\(b_1,\ldots,b_{d-1}\bmod q\)\\
\midrule
3&11&10&1&8&2,7,9,9,2,5,1,8,1\\
5&37&12&26&23&2,7,5,35,35,15,22,18,4,1,26\\
6&3&3&1&1&2,1\\
10&19&6&7&14&2,7,14,10,7\\
15&3&3&1&1&2,1\\
30&19&6&1&9&2,7,12,16,1\\
\bottomrule
\end{tabular}
\end{center}
For \(k=dh+r\) with \(0<r<d\), reduction modulo \(q\) gives
\(b_k\equiv a^h b_r\not\equiv0\pmod q\).
For \(k=dh\) with \(h\ge1\), put \(W=(C_n^d-aI)/q\), an integer
matrix. Because \(e^Tw=0\), \(e^TWw=b_d/q=D\). The ordinary
finite binomial expansion gives
\[
\frac{b_{dh}}{qh a^{h-1}}
=D+\sum_{j=2}^{h}\frac{q^{j-1}a^{1-j}}{j}
\binom{h-1}{j-1} e^T W^j w .
\]
For odd \(q\), \(j-1-v_q(j)\ge1\) for every \(j\ge2\).
All summands after \(D\) therefore belong to \(q\Z_q\).
It follows that \(v_q(b_{dh})=1+v_q(h)\). In particular
\(b_k\ne0\) for all \(k\ge1\).
Now at \(X=t_i/t_j\) we have \(Q_n(X)=0\) by
\eqref{eq:reciprocal}, whereas
\[
F_{3k+1}(X)=\frac{\sum_{\ell=1}^{3}t_\ell^{3k+1}}{t_j^{3k+1}}
=\frac{(-n)^{k+1}b_k}{t_j^{3k+1}}\ne0 .
\]
This proves nondivisibility for all six parameters without a cutoff.
\end{proof}

\begin{proof}[Prime case of Theorem~\ref{th:clm} via the six candidates]
The case \(p\equiv2\pmod3\) is \cite[Theorem 1.1(i)]{T1}. Let \(p\equiv1\pmod3\), so \(p\ge19\). By the reduction at the end of the proof of \cite[Theorem 1.1, pp.~23--24]{T2}, any irreducible factor of degree at most 11, up to scalar, must have the form
\[
X^6+3X^5+(w+6)X^4+(2w+7)X^3+(w+6)X^2+3X+1,
\]
where \(w\in\{3,5,6,10,15,30\}\). This is \(Q_w\). Since \(E_p\mid F_p\) and \(p=3k+1\), Proposition~\ref{prop:six} excludes all six values. The bound is sharp as a threshold among primes since \(E_{13}=-13Q_2\), of degree six.
\end{proof}
\subsection{Full trace-zero classification}
\begin{proposition}\label{prop:trace}
For positive integers \(n,k\),
\[
Q_n\mid F_{3k+1}\ \text{in }\Q[X]
\quad\Longleftrightarrow\quad s_k(n)=0
\quad\Longleftrightarrow\quad (n,k)=(2,4).
\]
\end{proposition}
\begin{proof}
The trace values of \(t,t^2,t^3\) are \(0,-2n,-3n\), so \(L(z)=-\Tr_{K/\Q}(tz)/n\). As \(t^3=-nu\), we get
\begin{equation}\label{eq:trace}
\Tr_{K/\Q}(t^{3k+1})=(-n)^{k+1}s_k(n).
\end{equation}
Let \(t_1,t_2,t_3\) be the distinct roots of \(f\). At \(X=t_i/t_j\), \(i\ne j\), the remaining ratio is \(-1-X\). Vieta's formulas give
\(A(X)=-n/t_j^2\) and \(B(X)=n/t_j^3\). Hence \(Q_n(X)=0\) and \(F_m(X)=\Tr(t^m)/t_j^m\). The six ratios are distinct because \(B(X)/A(X)=-1/t_j\) recovers \(t_j\), and then \(X\) recovers \(t_i\). They therefore exhaust the roots of the monic sextic \(Q_n\). This proves the first equivalence. For \(n\ge2\) the complete zero analysis of Section~\ref{unity} proves the second equivalence. For \(n=1\), \(u=(-t)^3\). The exponent 10 in the generator \(-t\) is not divisible by three.
\end{proof}
\section{Complete symmetry at every index}\label{fullsym}
Put $J=A^3/B^2$ and let $G_m(N)$ be the primitive associate with positive leading coefficient of $S_m(N)/N^{\lceil m/3\rceil}$. The three bases $X,1,-1-X$ are roots of $T^3-AT+B$. Multiplying them by $-A/B$ gives the normalized cubic at $N=-J$. Hence $F_m=(-B/A)^m S_m(-J)$.
\begin{proposition}\label{allindex}
For $m\ge2$ the irreducible factors of $E_m$ correspond bijectively to the irreducible factors of $G_m$ over $\Q$, with degrees multiplied by six. All roots of $G_m$ are positive and simple.
\end{proposition}
\begin{proof}
Put $h=\lfloor m/2\rfloor-\lceil m/3\rceil$.
In the variable $x=-X$ the original polynomial is, up to sign, $K_m=x^m+(1-x)^m+(-1)^m$. The logarithmic expansion of the power sum of $X,1,-1-X$ has terms
\[
 \frac{m}{i+j}\binom{i+j}{i} A^i(-B)^j,\qquad 2i+3j=m .
\]
The least exponents are $e_m,\delta_m$ respectively, each attained once. Indeed, writing $i=e_m+3r$, $j=\delta_m+2s$ gives $r+s=h$,
and the maximal degree occurs only for $r=h,s=0$. Thus the reduced
degree is $6h$. For $h=0$ there is nothing to prove.
The coefficients in Theorem~\ref{rec:trace} give $\deg G_m=h$. The angles $\theta\in(\pi/3,\pi/2)$ where
\[
 2\cos(m\theta)+(-1)^m(2\cos\theta)^m=0
\]
produce $h$ distinct values $N=-J(-x)$, where $x=e^{i\theta}/(2\cos\theta)$. The signs alternate at $j\pi/m$ for $\lceil m/3\rceil\le j\le\lfloor m/2\rfloor$, using the continuous endpoint values. At each test point the first
term is $2(-1)^j$ while the other has absolute value at most one.
Every interval between consecutive points therefore contains a root,
and $x+(1-x)=1$ with $1-x=\bar x$ converts the equation to $K_m(x)=0$. The identity for $F_m$ above makes each value a root. They are distinct since $N=(s-1)^3/s^2$ increases for $s=|x|^2>1$.

The involutions $x\mapsto1-x$ and $x\mapsto1/x$ preserve the nontrivial roots and generate a group of order six preserving $J(-x)$. We obtain $2h$ vertical roots with $|x|=|1-x|>1$, including the conjugates. Inversion gives $|x|<1$, $|1-x|=1$, and reflection gives $|x|=1$, $|1-x|<1$. These exhaust the degree. On the three sets complex conjugation acts, respectively, by $1-x,x/(x-1),1/x$. For the middle set, for instance, $|1-x|=1$ yields
$\bar x=x/(x-1)$ by expanding $(1-x)(1-\bar x)=1$.
Thus any Galois orbit meeting two sets is invariant under two distinct transpositions and hence the full group. Indeed a rational transformation sending a single member to a member preserves the orbit by Galois equivariance.

Suppose a Galois orbit lies on just one set. Transport it by the group to $|x|=1$, $|1-x|<1$. Its primitive integral irreducible polynomial $P$ is reciprocal with positive leading and constant coefficient $c$. Since $0<|P(1)|<c$, choose a prime $q\mid c$. The orbit under $x\mapsto x/(x-1)$ lies on the vertical rays. Denote its distinct irreducible polynomial by $R$. Both $P$ and $R$ divide $K_m$ over $\Q$. For even $m$, the primitive factor $P$ divides $K_m$ over $\Z$, so $c\mid2$. The transformed primitive polynomial $(x-1)^{\deg P}P(x/(x-1))$ also has constant coefficient of modulus $c$. Thus $c^2\mid2$, impossible.

For odd $m$, $P\mid K_m/x$ and $q\mid m$ by the constant term $-m$.
The transformed polynomial $R$ is primitive, since the substitution
in the homogenization is integral with determinant $-1$. Primitivity and $q\mid P(0)$ give a root $\xi$ with positive $q$-adic valuation by the Newton polygon. Its image $\xi/(\xi-1)$ has the same valuation. Write $r=v_q(m)$. The negative-slope edges of $K_m/x$ join consecutive vertices
\[
 (q^j-1,r-j),\qquad 0\le j\le r,\quad q^j<m .
\]
Indeed $v_q\binom mi\ge r-v_q(i)$ and equality holds at $i=q^j$ since $v_q(m-k)=v_q(k)$ for $1\le k<q^j$. Between successive displayed powers the heights are at least that of the left vertex. If $m=q^r$ the omitted last power leaves only heights at least one. Otherwise the last height is zero. Every descending edge drops by one. An edge of length $l$ thus accounts for $l$ roots of valuation $1/l$ and a single irreducible factor over $\Q_q$, since the denominator divides the degree of any such local factor. There is at most one descending edge with a given length,
since successive lengths are $q^{j-1}(q-1)$. Thus the two roots
from $P,R$ would share that factor, contradicting coprimality over $\Q_q$. This proves full symmetry.

The six points above any parameter are now in the same Galois orbit. Since conjugate parameters are themselves permuted transitively, the factor correspondence follows.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:clm}]
The rational list in Theorem~\ref{rec:trace} ends at thirteen. Hence each invariant factor has degree at least two for $m\ge14$. Apply Proposition~\ref{allindex}.
\end{proof}
\subsection{Alternative invariant proof}
We now combine Proposition~\ref{allindex} with the unity method
for a further proof at primes $p\equiv1\bmod3$.
The symmetry used in this prime case is also in \cite{Hel,KH}. Each irreducible factor of the primitive part of \(E_p(-X)\) has degree divisible by six. Its roots are stable under the maps \(X\mapsto1-X\) and \(X\mapsto1/X\). In our variable this is the group generated by \(X\mapsto-1-X\) and \(X\mapsto1/X\). Inspecting the fixed points of the three involutions and of their two order-three products gives the following list of points with shorter orbits on the projective line, namely \(0,-1,\infty\), the roots of \(A\), and \(1,-2,-1/2\). All have degree at most two. A sextic factor is therefore a single six-element orbit. The invariant \(J=A^3/B^2\) takes a rational value at its roots.
Let \(p=6h+1\ge19\) be prime and define (as in \cite{T2})
\begin{equation}\label{eq:Tp}
T_p(J)=\sum_{j=0}^{h-1}\frac{1}{3j+2}\binom{2h+j}{3j+1}J^j .
\end{equation}
Equivalently, by \cite[Corollary 2.5]{T2},
\[
T_p(J)=h\,{}_3F_2\left(2h+1,1-h,\tfrac12-h;
\tfrac43,\tfrac53;\tfrac{4J}{27}\right).
\]
The hypergeometric identity also follows by comparing the value
$h$ at zero and the successive coefficient ratios
\[
 \frac{4(2h+1+j)(1-h+j)(1/2-h+j)}
 {27(j+4/3)(j+5/3)(j+1)}\qquad(0\le j<h-1).
\]
We use the sign convention $F_p=1+X^p-(1+X)^p$. Equation \eqref{eq:coeff} gives \(s_{2h}(n)=pT_p(-n)\). Thus
\begin{equation}\label{eq:invariant}
E_p(X)=-pB(X)^{2h-2}T_p(J(X)).
\end{equation}
Evaluate at the ratios used in Proposition~\ref{prop:trace}. There \(J=-n\), \(F_p=BA^2E_p\), and \(B^{2h-1}A^2=n^{2h+1}/t_j^p\). Equation \eqref{eq:trace} proves equality at these ratios. Since distinct positive integers \(n\) give distinct invariant values, this gives infinitely many distinct points. Both sides are polynomials after clearing the displayed powers of \(B\).
The polynomial \(T_p\) is monic with positive integral coefficients. Indeed its leading coefficient is 1. Each coefficient \(c_j\) has both \(pc_j\) and \((3j+2)c_j\) integral by \eqref{eq:coeff} and \eqref{eq:Tp}, respectively, and \(3j+2<p\). A rational root must therefore be a negative integer \(-n\). For a hypothetical sextic factor \eqref{eq:invariant} would imply \(s_{2h}(n)=0\), impossible by Proposition~\ref{prop:trace} for \(p\ge19\).
\paragraph{Fermat sections.}
For an odd prime $p\ge17$, a point of $U^p+V^p=W^p$ on $U+V=W$ with $V\ne0$ has affine coordinate $X=U/V$ satisfying $F_p(X)=0$. The removed factors have degrees one or two and $V=0$ gives a rational point. Thus this line contains no closed point of degree three through eleven. This conclusion is confined to the specified line.

\section{Limits of the norm descent}\label{limits}
The binary form $H_n$ for $n\ge1$ is irreducible over \(\Q\), since \(\gamma\in K\setminus\Q\) and \([K:\Q]=3\). Its discriminant is \(-n^2(4n+27)^3\). The order $\Z[t]$ has discriminant \(-n^2(4n+27)\). The generator \(\gamma\) satisfies \(\gamma=2\alpha-\alpha^{-1}-1\). If
\[
C_{n,q}(X,Y)=\N_{K/\Q}\bigl(X-(q\alpha+\alpha^{-1})Y\bigr),
\]
then \(H_n(x,y)=C_{n,-2}(x+y,-y)\). This is an integral unimodular substitution. Another normalization, when \(3\mid n\), is the integral translation \(x=X+2nY/3\), \(y=Y\), which gives
\[
X^3-\frac{n(4n+27)}3XY^2-\frac{n(4n+27)^2}{27}Y^3.
\]
For other \(n\) the rational translation requires the integrality condition \(X+2nY/3\in\Z\). It does not identify unrestricted integer solution sets. These transformations, the trace identity \eqref{eq:trace}, the reciprocal identity \eqref{eq:reciprocal}, and the invariant identity \eqref{eq:invariant} relate the several normalizations of these equations. The restriction \(n\mid30\) for prime index and the invariant polynomial itself occur in \cite{T2}. Proposition~\ref{prop:val} is a uniform strengthening, and the certificate-and-lifting proof eliminates the exceptions.
Theorem~\ref{a} classifies the diagonal equation $H_n=n$. For $n=1$ the pairs are $(1,0),(5,1)$, for $n=4$ the pair is $(12,1)$, and for $n=c^3>1$ the pair is $(c,0)$. No others occur. The corresponding primitive solutions with $y>0$ and $|H_n|\mid n$ are precisely
\[
 (n,x,y)=(1,5,1),(2,15,2),(4,12,1).
\]
By \cite[Table 2]{HM} these yield second parameters $300763,208974222,3456000$, respectively. The divisor calculation alone covers the indicated part of the Hoshi--Miyake criterion, which allows $\lambda^2\mid n^3(4n+27)^5$ with further conditions. In particular the examples
\[
 H_8(2,-3)=2^{13},\quad H_{27}(0,-1)=3^7,\quad
 H_{54}(117,1)=3^{10},\quad H_{108}(216,1)=-4\cdot3^{10}
\]
rule out dropping all the local conditions in Theorem~\ref{b}. At $27$ the exponent is exactly $e+4$ for $e=v_3(27)$. Even $3^7$ at $27$ meets the broader square-divisibility requirement of \cite{HM}. These examples show where the descent can fail. Whether the corresponding field parameters are integral is a separate question.

Theorem~\ref{fields} answers the field question by a separate argument. It does not enumerate all primitive Thue solutions at unrestricted right-hand sides. Theorem~\ref{th:clm} gives a degree bound, leaving irreducibility open when several orbits can occur.
\section{Code and reproducibility}
For the code, data and reference outputs for all three papers, see \cite{NormCode} (Zenodo DOI \href{https://doi.org/10.5281/zenodo.25884860}{10.5281/zenodo.25884860}). Build and test instructions are in the README file in the Verification directory.

The file \texttt{verify.py} in the trace directory verifies both signed trace tables. The unity and matrix scripts give independent coefficient
checks. The invariant test in the unity script uses
$(1+X)^p-X^p-1=-F_p$, accounting for the opposite overall sign
in \eqref{eq:invariant}. The six-candidate script uses $F_m$ directly. The script \texttt{norms\_verify.py} checks the two additional recurrence tables. For the field classes run \texttt{unit\_pairs.py}, then feed \texttt{units.dat} to the C++17 program \texttt{unit\_scan.cpp}. Unsigned overflow implements reduction modulo $2^{64}$. The verifier \texttt{unit\_results.py} uses the independent
congruences and lifts of Section~\ref{smallcheck} for $46$ cubics.
The script \texttt{local\_valuations.py} compares Proposition~\ref{exact}
with direct subdivision of residue classes for $1032$ cubics through
excess valuation twelve and $66$ singular examples through thirty.
These finite comparisons impose no limit on the valuation criterion. Both field calculations
recover all fourteen pairs. Either finite verification suffices for
the last step of Theorem~\ref{fields}.

\subsection*{Use of AI and verification}
ChatGPT and Codex assisted with mathematical exploration, proof drafting, code and checks. The computations certify the finite statements only through the arguments given here. The proofs have not been formally verified. 
\end{document}